\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,enumitem,fancyhdr,needspace,tikz,longtable}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\definecolor{marine}{HTML}{12304B}\definecolor{teal}{HTML}{096359}\definecolor{rust}{HTML}{934526}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={The transfer law and the limits of the half cube},pdfauthor={Aditya Bhattad},
  pdfsubject={A proof of the two-strand law, Fourier symmetry for directed periods, and barriers on the routes to full Weil domains}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -1ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{marine}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -1ex minus -.2ex}{1ex plus .2ex}{\normalfont\large\bfseries\color{teal}}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{0pt}{1.5ex plus .5ex minus .2ex}{-.8em}{\normalfont\bfseries\color{teal}}}
\makeatother
\newcommand{\parthead}[2]{\par\needspace{14\baselineskip}\bigskip\pdfbookmark[0]{Part #1. #2}{part#1}{\sffamily\bfseries\color{teal}PART #1\par}\vspace{2pt}{\LARGE\bfseries\color{marine}#2\par}\vspace{4pt}{\color{teal}\hrule height .7pt}\vspace{6pt}}
\setlist{itemsep=.25em,topsep=.2em,leftmargin=1.7em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}\newcommand{\HH}{\mathbb H}
\newcommand{\cO}{\mathcal O}\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}\newcommand{\cV}{\mathcal V}\newcommand{\cD}{\mathcal D}

\newcommand{\ev}{\operatorname{ev}}\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\SU}{\operatorname{SU}}\newcommand{\Hg}{\operatorname{Hg}}
\newcommand{\eps}{\varepsilon}\newcommand{\ii}{\mathrm i}
\newcommand{\gam}{\gamma}

\newcommand{\repourl}{https://github.com/pissedmf/chiral-obstructions-half-cube}
\newcommand{\repo}[1]{\href{\repourl/blob/main/#1}{\texttt{#1}}}
\newcommand{\src}[2]{\href{\repourl/blob/main/#1}{\texttt{#2}}}
\newcommand{\Cref}[1]{\cite[#1]{C}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}

\newcommand{\sfa}{\mathsf a}\newcommand{\sfb}{\mathsf b}
\newcommand{\lie}[1]{\mathfrak{#1}}

\begin{document}
\thispagestyle{plain}
{\color{marine}\huge\bfseries The transfer law and the limits of the half cube\par}
\medskip
{\color{teal}\large A proof of the two-strand law, Fourier symmetry for directed periods,\\ and barriers on the routes to full Weil domains\par}
\medskip
{\sffamily\bfseries Aditya Bhattad}\enspace {\small\sffamily \quad$\cdot$\quad 4 January 2027 \quad$\cdot$\quad \href{\repourl}{code and source notes}}\par
\smallskip
{\small\sffamily\color{teal}Research, exposition and Lean formalization by Grok 5 in Grok Build}

\begin{abstract}\noindent
We pursue the open directions left by \emph{Chiral obstructions on the half cube}. The conjectured transfer-matrix law for higher obstructions on paths of elliptic curves is proved in every length: after a change of homological gauge the contributing trees are pairs of sweeps along the path, and these sweeps are the two strands of the law. The quarter turns in the law come from Fourier--Mukai transforms on single axes. For one-directional periods this symmetry yields a selection rule that lists every multidegree in which an obstruction can occur. None occurs below order ten; the first, at order ten, is present and can be cancelled by a reverse period entry, while cancellation at all orders remains open. On the routes toward full moduli spaces we obtain mostly barriers. Cubic terms cap scalar deformations on five curves at dimension $20$, and a Wronskian count limits every axis to four neighbours whatever matrix coefficients are used, which rules out dense half-cube constructions of the known kind when the pure cubic term is required to vanish. Outside $\Q(\ii)$ the size of combinatorial seeds on four or more curves must grow with the discriminant. We also explain why hyperkähler geometry cannot supply Weil classes beyond fourfolds, examine what Bridgeland stability says about secant objects, and set up the seed formalism for Hodge classes of non-Weil type. An accompanying Lean development checks much of the combinatorial and algebraic core.
\end{abstract}

\section{Introduction}\label{sec:intro}

The paper \cite{C} studied how far the half-cube construction of \cite{Q} extends beyond Gaussian Weil eightfolds. That construction deforms a sum of shifted line bundles on a product of $n$ elliptic curves inside a partly noncommutative deformation and transports the outcome to a Weil $2n$-fold. In \cite{C} it was carried to $n=5$, giving a $15$-dimensional locus in a $25$-dimensional moduli space, and several directions for going further were proposed. Here we follow each of them as far as we can.

\subsection{Results}
\paragraph{The transfer law is a theorem.} The leading obstruction on a chord of length $m$ is a sum over closed walks using each of $m$ edges twice. Theorem~\ref{thm:law} proves the formula conjectured in \Cref{\S7.2} for all $m$. The main device is an auxiliary differential graded algebra, with a handful of generators per curve, in which this sum is a well-defined Massey product (Proposition~\ref{prop:reduce}). Choosing the contraction so that only balanced bracketings survive leaves exactly one family of trees. Each such tree consists of two sweeps through the path, and the sum over pairs of sweeps is the two-strand transfer matrix.

\paragraph{Fourier symmetry and directed periods.} A Fourier--Mukai transform on axis $k$ multiplies the period entries $Z_{kj}$ by $\ii$ (Lemma~\ref{lem:kernel}). When periods run one way around a cycle, these transforms can be compensated by rescaling, and every solution of the quartic equations is fixed by the compensated transforms. The resulting selection rule (Theorem~\ref{thm:select}) allows at most one scalar obstruction in each multidegree. Obstructions live on chords of odd length $L\ge3$ and start at order $4L-2$ (Proposition~\ref{prop:pattern}). The first one is nonzero in computation and is removed by a reverse entry whose effect the transfer law predicts. We formulate the all-orders problem as one of assigning controls to obstructions and solve it for one infinite family (Proposition~\ref{prop:control}); the remaining families are open.

\paragraph{Barriers on the way to full domains.}
\begin{itemize}
\item On five curves, denser graphs bring back cubic terms on stars. These take a quaternionic normal form and bound the attainable dimension by $20$ (Theorem~\ref{thm:twenty}), short of the $22$ needed for global consequences.
\item For any $n$ and any matrix coefficients, a cubic term with a repeated edge forces the sections used at one axis to have disjoint zero divisors inside a common Wronskian divisor. At most four fit (Theorem~\ref{thm:four}), so at most $5n$ leading coordinates are available when the pure cubic term vanishes.
\item Sums of shifted products that respect the local conservation law on a connected graph need $2^{n-1}$ constituents (Theorem~\ref{thm:support}). From four curves on, no fixed pattern of multiplicities serves infinitely many fields $\Q(\sqrt{-q})$ (Theorem~\ref{thm:rigid}). On the positive side, the primary equation for weighted half cubes is solvable on every graph for every field (Theorem~\ref{thm:lift}).
\item For $n\ge3$ the group $\SU(n,n)$ cannot act on a Hodge structure of K3 type (Theorem~\ref{thm:k3}). Secant classes pass the numerical tests for Bridgeland stability without being singled out by them.
\end{itemize}

\paragraph{Beyond Weil classes.} We describe the analogue of a secant seed for Hodge classes attached to Lie projectors, compute the obstruction rank $2008$ for the smallest tensor family, and work out a test case on $E^4$ governed by the Cayley form (Theorem~\ref{thm:cayley}).

\subsection{Status}
Nothing here establishes a new case of the Hodge conjecture. Parts~I and~II are internal to the deformation model of \cite[\S3]{Q}. The proof in \S\ref{sec:proof} is complete for paths in increasing order. In Part~II the kernel identities, the invariance of the leading solution and the combinatorics of the selection rule are proved; applying the rule at all orders relies on the equivariant lifting procedure of earlier notes, and the statements about order ten rest on numerical computation in that model. Parts~III and~IV summarize five supplementary notes \cite{Ndense,Nmatrix,Nstable,Nseeds,Nproj}, which contain full proofs, computations and further caveats. Theorems quoted from the preprints \cite{XVIII,XIX,XX} are used only for context in \S\ref{sec:stable}. This paper is unrefereed and makes no claim of priority. Section~\ref{sec:formal} describes which steps have been checked in Lean and records how the paper was produced.

\parthead{I}{The transfer law}
\section{Statement of the transfer law}\label{sec:law}

\subsection{Recollections}
We keep the notation of \Cref{\S2}. The seed $F=\bigoplus_{c\in\cV}M_c[t_c]$ on $E_0\times\dots\times E_{n-1}$ is indexed by the vectors $c\in\{0,1\}^n$ of even weight, with $M_c=\boxtimes_iL_i^{\eps_i(c)}$, $\eps_i(c)=2c_i-1$ and $t_c=-|c|/2$. A deformation is a matrix $Z=K+\ii D$ with $K$ symmetric and $D$ skew, and the curvature it induces on $M_c$ has coefficient $\mu_{ab}=-\ii(Z_{ab}\gam_{ab}-Z_{ba}\gam_{ba})$ at $u_au_b$, where $\gam_{ab}(c)=\ii^{c_b-c_a}$.

An arrow along the edge $e=\{i,j\}$ runs from $c$ to $c^e$. On each of the two axes it carries a section $x$ of $L^2$ if the bit is raised and a dual form $y$ if it is lowered. We call the arrow a \emph{jump} if $c_i=c_j$ and a \emph{swap} otherwise. Its coefficient is $w_{e,0}$ or $w_{e,1}$, with $w_{e,0}^2=-2d_e$ and $w_{e,1}^2=-2k_e$, times a phase. The phases are chosen so that arrows along disjoint edges anticommute. On the cycle $C_n$ we use the phases \Cref{(5)}, multiplied on the edge $\{k,k+1\}$ by $e^{-t_k\eps_k}$ for moduli $t\in\C^n$.

The pure transferred operation of order $N$ is computed from the recursion $A_1=\delta$, $A_N=-H\sum_{i+j=N}A_iA_j$ and the projection of $\sum_{i+j=N}A_iA_j$ to cohomology, where $H$ is the tensor product of the Hodge contractions of the individual curves, taken in a fixed order \cite[\S3.2]{Q}.

\subsection{Local constants}
Fix one curve and two channels. For $f_{ij}=h(x_iy_j)$ and the mean $\langle\,\cdot\,\rangle$ put
\[
F(ij,kl)=\langle f_{ij}f_{kl}\rangle,\qquad G(ij,kl)=\langle x_ih(y_jf_{kl})\rangle,
\]
\[
K(i,j,k,l)=G(ij,kl)+G(il,kj)-F(ij,kl).
\]
This is the constant of \cite[\S4.3]{Q}; our $G$ is the negative of the one there. Both $F$ and $G$ are symmetric under exchange of their arguments. For a string of four letters $y_lx_ky_jx_i$ that begins with a lowering we set its constant equal to $K(i,j,k,l)$.

On a path with edges $e=\{a,v\}$ and $f=\{v,b\}$ write $K_v=K(efef)$, $K'_v=K(fefe)$, $K''_v=K(effe)$ and $K^{\rm s}_v=K(eeff)$. The forward loop of the cherry $(a,v,b)$ raises $c_v$ along $f$ and lowers it along $e$. With the amplitudes $x_v,y_v$ of \Cref{\S4.1} at $c=0$ put $N_v=2K''_v$, $X_v=-\ii x_v$, $Y_v=-\ii y_v$.

\subsection{The theorem}
Let $a=a_0<a_1<\dots<a_m=b$ be $m+1$ consecutive axes of $C_n$ in increasing tensor order, $2\le m<n-1$, so that the path does not contain the closing edge $\{n-1,0\}$. Consider the pure operation of order $2m$ restricted to words in which each edge of the path occurs exactly twice. Its output is a multiple $D(c)\,u_au_b$. For a word starting at $c$ let $h_k\in\{-1,0,1\}$ be half the number of raisings minus half the number of lowerings of $c_{a_k}$ along $\{a_k,a_{k+1}\}$, and let $D_h(c)$ be the sum over words of class $h$.

Write $z_k=Z_{a_ka_{k+1}}$, $\bar z_k=Z_{a_{k+1}a_k}$, abbreviate $N_{a_k},X_{a_k},Y_{a_k}$ to $N_k,X_k,Y_k$, put $h_0=h_m=0$ and
\[
C_h=\prod_{k=1}^{m-1}V_k(h_k)\prod_{k=0}^{m-1}E_k(h_k,h_{k+1}),\qquad V_k(0)=N_k,\ V_k(1)=X_k,\ V_k(-1)=Y_k,
\]
where $E_k(s,t)$ equals $z_k$ if $s=t=0$, equals $1$ if exactly one of $s,t$ vanishes, equals $(z_k-\bar z_k)^{-1}$ if $s=t\ne0$ and $(z_k+\bar z_k)^{-1}$ if $s=-t\ne0$.

\begin{theorem}\label{thm:law}
Let the phases be \Cref{(5)} deformed by arbitrary moduli, and let $z_k^2\ne\bar z_k^2$ for all $k$. For every $m\ge2$ and every $h\ne0$,
\[
D_h(c)=\ii\,C_h\;\ii^{-\sum_kh_kc_{a_k}}\,\gam_{ab}(c),
\]
and $D_0(c)=\ii\,C_0\,\gam_{ab}(c)-\ii\bigl(\prod_kN_k\prod_k\bar z_k\bigr)\gam_{ba}(c)$.
\end{theorem}

This is \Cref{Conjecture 7.1} for paths in increasing order. The proof occupies \S\ref{sec:proof}. It uses the following properties of the local constants and nothing else about the curves: $F$ and $G$ are symmetric, so that $K(effe)=K(feef)$ and $K(eeff)=K(ffee)$, and the contraction on each curve commutes with inversion and with the translation that separates the two channels. In fact the identity holds for arbitrary symmetric $F,G$.

\begin{corollary}\label{cor:consequences}
\Cref{Propositions 7.4 and 7.5(a)} hold unconditionally on such paths. In particular, at a solution of the quartic equations ($X_k=\ii Y_k$) the output of a doubled path is a combination of terms $\eps_T\gam_{ab}$ with $|T|$ even and of $\gam_{ba}$, and for directed $Z$ it is a multiple of $\gam_{ab}$.
\end{corollary}

\begin{remark}[other paths]\label{rem:seam}
The conjecture in \cite{C} was stated for every path along $C_n$. Reordering the tensor factors is an isomorphism of graded algebras which multiplies each arrow by a sign depending only on its two bits. So Theorem~\ref{thm:law} extends to any path, in any tensor order, whose phases become those used below after this reordering, up to moduli and rescaling of vertices. For paths across the closing edge of $C_n$ with the phases \Cref{(5)} this compatibility was observed numerically in \cite{C}. We have not proved it in general: on an open path with at least four axes there are further moduli, attached to triples of consecutive edges \Cref{Corollary 3.2}, which the cherry amplitudes do not detect.
\end{remark}

\section{Proof of the transfer law}\label{sec:proof}

The proof has four steps. We pass to a gauge in which the signs attached to shifts become local. We show that the output depends on each interior curve only through the constants $K$, by replacing the Dolbeault complexes with a small auxiliary algebra in which the output is an intrinsic Massey product. In that algebra we choose a contraction for which the surviving trees are pairs of sweeps along the path. Finally we evaluate their signs and sum.

From now on the axes of the path are numbered $0,\dots,m$ and edge $k$ joins $k$ to $k+1$. At an interior axis $k$ the letter $\mathsf L$ denotes a visit along edge $k-1$ and $\mathsf R$ a visit along edge $k$.

\subsection{A local gauge}\label{ssec:gauge}
In the convention of \cite{Q} a cochain from $c$ to $d$ of raw degree $r$ is multiplied on the left by later cochains with the Koszul sign alone, and $H$ carries the sign $(-1)^{t_d}$. Rescale every such cochain by $(-1)^{rt_c}$. For $R$ from $c$ to $d$ and $L$ from $d$ to $d'$ write $Q(R)=|d|-|c|$. The rescaled operations are
\[
L\cdot R=\ii^{\,Q(R)\,r(L)}\,(-1)^{\kappa(L,R)}\,(\text{tensorwise product}),\qquad
H_k=(-1)^{\kappa_k}\,\ii^{\,Q}\,h_k ,
\]
where $\kappa(L,R)$ counts pairs of odd factors with the factor of $L$ after that of $R$, and $\kappa_k$ counts odd factors before $k$. These formulas define a differential graded algebra on the whole cube $\{0,1\}^{m+1}$. Diagonal cochains are unaffected.

For an arrow on edge $k$ out of $c$ put $\alpha=1-2c_k$, $\beta=1-2c_{k+1}$ and $\eta=(\alpha+\beta)/2\in\{-1,0,1\}$. Let $B_k$ and $F_k$ be the numbers of ones among the bits before $k$ and after $k+1$.

\begin{lemma}\label{lem:gauge}
On $\cV$ the phases \Cref{(5)}, written in the rescaled convention, equal $\ii^{-\eta B_k}\,\ii^{-\alpha}\,\ii^{\eta}$. Up to the moduli and a rescaling of vertices they agree with $\ii^{\,\eta F_k}$. In this last gauge the output $D(c)$ does not depend on the bits outside the path.
\end{lemma}
\begin{proof}
In quarter turns \Cref{(5)} is $F_k(\alpha-\beta)/2-B_k\beta$, and rescaling adds $(c_k+c_{k+1})|c|$. Subtracting $-\eta B_k$ leaves $(B_k+F_k)(\alpha-\beta)/2+(c_k+c_{k+1})|c|$. For a jump this is $0$ or $2|c|$, and for a swap it is $(\alpha+1)|c|-\alpha$. As $|c|$ is even, the difference is $\eta-\alpha$ modulo $4$. The factor $\ii^{-\alpha}$ is a modulus and $\ii^\eta$ is the coboundary of $\ii^{|c|/2}$. Next, $\eta(B_k+F_k)$ vanishes on swaps and equals $\eta(|c|-1+\eta)$ on jumps, so it is the coboundary of a function of $|c|$. In the gauge $\ii^{\eta F_k}$, ones to the right of the path contribute $\eta F_{\rm out}$ on every edge, again a coboundary.
\end{proof}

Henceforth the coefficient of an arrow is $w_{k,p}\,\lambda_k^{\alpha}\,\ii^{\eta F_k}$ with $\lambda_k=-\ii e^{t_k}$, and $F_k$ counts only bits on the path. Every word of class $h$ is multiplied by $\prod_k\lambda_k^{2h_k}$. It is therefore enough to prove that the totals $\sum_hD_h(c)$ agree for all $\lambda\in(\C^\times)^m$.

\subsection{Which local terms survive}
Expand the recursion into plane binary trees. A tree with $2m$ leaves has $2m-2$ internal edges, each carrying one homotopy on one axis.

\begin{lemma}[{\cite{star5}}]\label{lem:sieve}
In every tree contributing to $D(c)$, each interior axis carries exactly two homotopies and the endpoints none. On an interior axis the two homotopies act either on the pairs of visits $(1,2)$ and $(3,4)$, contributing $F$, or on one pair and on a triple $yxy$ containing it, contributing $G$. No projection of a block of two or three visits on an interior axis occurs.
\end{lemma}
\begin{proof}
The four visits to an interior axis have total raw degree two and the output there has degree zero; at an endpoint input and output both have degree one. A homotopy applied after the fourth visit is annihilated by the final projection, since $ph=0$. If a same-channel pair is projected to $u$, at most one homotopy fits below the fourth visit. Projections after three visits vanish by inversion. The remaining possibilities are the two listed; a triple $xyx$ containing a contracted pair has degree zero.
\end{proof}

Consequently $D(c)$ is, for a fixed order of contraction, a multilinear polynomial in the numbers $F$ and $G$ attached to the strings of visits at the interior axes.

\subsection{An auxiliary algebra}
Let $s$ be a string of four letters alternating between $x$ (degree $0$) and $y$ (degree $1$). We attach to each interval of $s$ a complex concentrated in degrees $0$ and $1$, with associative products under concatenation. All products of two elements of degree one are zero.
\begin{itemize}
\item One letter: the letter itself.
\item Two letters: their product $g$ in degree $1$ and $f$ in degree $0$ with $df=g$.
\item $xyx$: $t=xg=gx$ in degree $1$ and $p=xf=fx$ in degree $0$, $dp=t$.
\item $yxy$: $n_1=yf$ and $n_2=fy$ in degree $1$, both closed, and $r_1,r_2$ with $dr_i=n_i$.
\item Four letters: $A=fg$ and $A'=gf$ in degree $1$; in degree $0$, $z_0=ff$ with $dz_0=A+A'$, and the products $z_1,z_2$ of $r_1,r_2$ with the outer $x$, so that $dz_1=A'$ and $dz_2=A$. The product of $p$ with the outer $y$ is $A$ for $xyxy$ and $A'$ for $yxyx$.
\end{itemize}
The Leibniz rule and associativity hold by inspection. The complexes on two and three letters are acyclic, and on four letters the cohomology is spanned by $\zeta=z_1+z_2-z_0$.

Call a string in $\{\mathsf L,\mathsf R\}$ admissible if it contains each letter at most twice. For an interior axis $k$ let $\cD_k$ be the category with objects $0,1$ whose morphisms out of $c_k$ are the direct sum, over admissible strings $s$, of one copy of the complex attached above to the type of $s$. The product of elements over $s$ and $s'$ is their concatenation over $ss'$ if that string is admissible and zero otherwise. This is a differential graded category graded by the numbers of visits of each kind. For an endpoint let $\cD_k$ have the single letters and, after two visits, one closed class $u$ of degree one.

Let $\cA=\bigoplus_\nu\cA_\nu$, $\nu\in\{0,1,2\}^m$, be the tensor product of the $\cD_k$ over the vertices reachable from $c$, with the signs of \S\ref{ssec:gauge} and with $\nu_k$ recording the number of visits to edge $k$. The arrows define a closed element $\delta=\sum_kU_k$ of degree one.

Choose on the top complex of each string the inclusion of $\zeta$ and any projection $P$ with $P(\zeta)=1$, extended to a contraction with the usual side conditions. On shorter intervals the contraction is unique. Given such choices and an order of the axes, form the tensor contraction of each $\cA_\nu$ and run the recursion grade by grade: $S_\nu=\sum_{\nu'+\nu''=\nu}A_{\nu'}A_{\nu''}$, $A_\nu=-HS_\nu$. The class of $S_{(2,\dots,2)}$ at $c$ lies in the tensor product over $k$ of the spaces spanned by the $\zeta_s$, $s$ running over strings of length four. Pairing it with the product of the functionals $\zeta_s\mapsto\kappa_k(s)$ gives a number $\Phi(c)$.

\begin{lemma}\label{lem:compare}
Suppose all $\kappa_k(s)\ne0$ and let $\kappa_k(s)P$ take on $z_0,z_1,z_2$ the values $F,G,G$ of the corresponding real terms. Then for the same order of contraction $\Phi(c)=D(c)$.
\end{lemma}
\begin{proof}
The count of Lemma~\ref{lem:sieve} applies verbatim in $\cA$, where moreover no intermediate projection exists. The surviving trees and their signs are the same in both recursions. Projecting a completed axis before the top changes nothing, as only units are multiplied onto it afterwards.
\end{proof}

\begin{lemma}\label{lem:inv}
For $1<|\nu|<2m$ one has $H^1(\cA_\nu)=0$, and $H^2(\cA_\nu)=0$ unless $\nu$ is the indicator of two disjoint edges, in which case $[S_\nu]=0$. Consequently $\Phi(c)$ is independent of all choices of contractions.
\end{lemma}
\begin{proof}
An interior axis with two or three visits kills the cohomology. If some $\nu_k=2$ and no interior axis has two or three visits, then every $\nu_k=2$. Otherwise the support of $\nu$ is a set of pairwise disjoint edges and the cohomology sits in degree $|\nu|$. For two disjoint edges $[S_\nu]=0$ is the anticommutation of the arrows.

Now let $(A_\nu)$ and $(A'_\nu)$ be any two families, agreeing for $|\nu|=1$, that satisfy $dA_\nu=-S_\nu$ below the top. Inductively $R=dA+A^2$ vanishes there and $S_\nu$ is closed, because $dR=[R,A]$. If the families agree below $\nu$, then $A'_\nu-A_\nu$ is closed, hence exact. A gauge transformation $1+v_\nu$ removes the difference and conjugates $R$, which leaves its leading class unchanged.
\end{proof}

\begin{proposition}\label{prop:reduce}
$D(c)$ depends on the local data at axis $k$ only through the constants $\kappa_k(s)$, and equals $\Phi(c)$ computed with $P(z_0)=-1$, $P(z_1)=P(z_2)=0$ and with the axes contracted in increasing order.
\end{proposition}
\begin{proof}
Combine Lemmas~\ref{lem:compare} and~\ref{lem:inv}. Both sides are polynomial in $F,G$ and no $\kappa_k(s)$ vanishes identically, so the nonvanishing assumption in Lemma~\ref{lem:compare} may be dropped.
\end{proof}

In the Dolbeault model the combination $x_ih(y_jf_{kl}+y_lf_{kj})-f_{ij}f_{kl}$ is closed for alternating strings but differs from a constant by a total derivative for nested ones \cite[\S1]{hecke}. This is why the reduction passes through an auxiliary algebra, and why $N_k$, unlike $K_kK'_k$, depends on the choice of projection.

\subsection{Trees in the balanced gauge}
Call the choice $P(z_0)=-1$ the \emph{balanced gauge}. A term in which an interior axis has paired visits $(2,3)$, or has three visits, or carries $A$ or $A'$, can only end in $z_1$, $z_2$ or in nothing. We discard all such terms. At each node the homotopy falls on the lowest interior axis whose state is neither empty, nor a single letter, nor complete; if that state is a contracted pair the term dies.

\begin{lemma}\label{lem:shapes}
Every surviving term below the top is of one of two kinds.
\begin{enumerate}[label=(\roman*)]
\item An \emph{open} term $O[i,j]$, using each edge in $[i,j]$ once. For $i<j$ it arises by joining the single edge $i$ to $O[i+1,j]$.
\item A \emph{closed} term $C[i,j]$, using each edge in $[i,j]$ twice. Its state is $f$ at axis $i$ if $i>0$; at axis $j+1<m$ it is $g$ if $i>0$ and $f$ if $i=0$. It arises by joining two copies of $O[i,j]$, or, when $i=0$, by joining $C[0,k-1]$ and $C[k,j]$.
\end{enumerate}
At the top one joins two copies of $O[0,m-1]$ or $C[0,k-1]$ with $C[k,m-1]$.
\end{lemma}
\begin{proof}
By induction on the size. Two open terms on the same interval give a closed term, contracted at its lowest end. Two adjacent open terms $O[i,k-1]$, $O[k,j]$ create one pair at $k$, which is reached only if $i=k-1$. Overlapping unequal intervals, or an open and a closed term that touch, produce three visits at some axis. Two adjacent closed terms $C[i,k-1]$, $C[k,j]$ can be joined only if the first has state $f$ at $k$, that is $i=0$. In every combination of nonadjacent terms the lowest relevant axis carries $f$ or there is none.
\end{proof}

\begin{lemma}\label{lem:seq}
$\Phi(c)$ does not depend on the constants of the sequential strings $\mathsf{LLRR}$ and $\mathsf{RRLL}$, provided these two agree.
\end{lemma}
\begin{proof}
Sequential strings occur exactly where $C[0,k-1]$ is joined to $C[k,j]$. Fix a vertex $c$ and let $X,Y$ be the sums of the surviving terms of these two kinds at $c$. Each has raw degree one, carried by axis $0$ and by axis $j+1$ respectively, and $Q=0$. The two orders of composition have opposite Koszul signs and produce on axis $k$ the elements $z_0$ of $\mathsf{LLRR}$ and $\mathsf{RRLL}$. After weighting and applying the same operation to both, the contributions of $XY$ and $YX$ cancel.
\end{proof}

\subsection{Strands}
The remaining terms are pairs of sweeps, each sweep traversing every edge once. Record a traversal of edge $k$ out of $(c_k,c_{k+1})=(a,b)$ by the bits $\sigma_k=a$ and $\sigma_{k+1}=1-b$. Consecutive traversals in one sweep agree on the shared axis, because one raises and the other lowers it. Thus a sweep is a \emph{strand} $\sigma\in\{0,1\}^{m+1}$. A swap keeps $\sigma$ fixed, an upward jump is $(\sigma_k,\sigma_{k+1})=(0,1)$, and $\eta=\sigma_{k+1}-\sigma_k$.

\begin{lemma}\label{lem:bij}
The surviving pairs of sweeps starting at $c$ correspond bijectively to pairs of strands $(\sigma,\tau)$ with $\sigma_0=c_0=1-\tau_0$ and $\sigma_m=1-c_m=1-\tau_m$. In each sweep, edge $j<m-1$ is traversed before the edges above it if $\sigma_{j+1}\ne c_{j+1}$ and after them otherwise.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:shapes} each sweep is built by attaching edges $m-2,\dots,0$ on either side of the block above. The side is forced by the bit at the shared axis. After the first sweep only the endpoint bits have changed.
\end{proof}

For such a pair, $h_k=1-\sigma_k-\tau_k$, and the string at axis $k$ is alternating or nested according as $h_k\ne0$ or $h_k=0$. The contribution of the pair is $\ii^{E}\prod_k(-\kappa_k)$ times the product of the $2m$ coefficients $w\lambda^{\pm1}$.

\subsection{Signs}
\begin{lemma}\label{lem:sign}
$E\equiv U-\sigma_0-\sigma_m-\sum_{k=1}^{m-1}h_kc_k\pmod4$, where $U$ is the number of upward jumps in the two strands.
\end{lemma}
\begin{proof}
Consider one strand $\sigma$ in a sweep whose initial bits are $b_0,\dots,b_m$, so $b_m=1-\sigma_m$. When edge $j$ with bits $(x,x')=(\sigma_j,\sigma_{j+1})$ is attached to the block on $[j+1,m-1]$, the edge has raw degree $1-\eta$ and the block has raw degree $x'+1-\sigma_m$ and displacement $Q=2(\sigma_m-x')$. The homotopy contributes $2+(1-2x)+(2\sigma_m-1)+2x\equiv2+2\sigma_m$. If the edge comes first, the product contributes $2(1-\eta)(x'+1-\sigma_m)+2\eta(x'+1-\sigma_m)$ and the total is $2x'$. If it comes second, the product contributes $2(\sigma_m-x')(1-\eta)$, the gauge contributes $\eta(2\sigma_m-1)$, and the total is $2+x-x'+2xx'$. In both cases the far end drops out, and with $\beta=b_{j+1}$ the total is
\[
[x<x']+\eta(\beta-1)+2(1-\beta).
\]
Adding the static gauge $\eta\sum_{i>j+1}b_i$ and summing over $j<m-1$ gives, up to the terms $2(1-\beta)$ which cancel between the strands,
\[
U_{<m-1}(\sigma)+\sum_{0<i<m}(\sigma_i-\sigma_0)c_i-\sigma_m(\sigma_{m-1}-\sigma_0)
=U(\sigma)+\sum_{0<i<m}(\sigma_i-\sigma_0)c_i-\sigma_m+\sigma_0\sigma_m .
\]
Joining the two sweeps costs $2\sigma_0\sigma_m$, the factor $\ii^{Q r}$ being trivial modulo four. Summing over both strands yields the claim.
\end{proof}

\subsection{Summation}
Attach to a step of a strand the amplitude $\omega_k(x,x')=w_{k,1}$ if $x=x'$, $\ii w_{k,0}$ for an upward jump and $w_{k,0}$ for a downward one. Put $\sfa_k=w_{k,1}/(\sqrt2\,\ii)$ and $\sfb_k=w_{k,0}/(\sqrt2\,e^{\ii\pi/4})$, so that $\sfa_k^2=(z_k+\bar z_k)/2$ and $\sfb_k^2=(z_k-\bar z_k)/2$. Then $\omega_k=\sqrt2\,\ii\,\Delta g_k\Delta^{-1}$ for $g_k=\bigl(\begin{smallmatrix}\sfa_k&\sfb_k\\ \sfb_k&\sfa_k\end{smallmatrix}\bigr)$ and a fixed diagonal $\Delta$. Since the two strands have opposite bits at both ends, $\Delta$ cancels and $\prod\omega=(-2)^m\prod g_k$. With $\ii^{-\sigma_0-\sigma_m}=-\ii\gam_{0m}(c)$ the contribution of $(\sigma,\tau)$ is
\[
2\,\ii\,\gam_{0m}(c)\prod_{k=1}^{m-1}\bigl(2\kappa_k\,\ii^{-h_kc_k}\bigr)\prod_{k=0}^{m-1}g_k(\sigma_k,\sigma_{k+1})\,g_k(\tau_k,\tau_{k+1}),
\]
the moduli being absorbed into $\kappa_k\mapsto\lambda_k^{\pm2}\kappa_k$.

At the base point $c=0$ the holonomy of either loop in our gauge is trivial, and $X_k=\ii K'_k\,w_{k-1,0}w_{k-1,1}w_{k,0}w_{k,1}\lambda_k^2=\lambda_k^2K'_k\sqrt{S_{k-1}S_k}$ with $\sqrt{S_k}=2\sfa_k\sfb_k$, and likewise for $Y_k$. Hence $2\kappa_k$ is precisely the vertex tensor $\Lambda_k$ of \Cref{Proposition 7.3}. Let $\mathsf M_{\epsilon\epsilon'}$ be the matrix coefficient of $(g^{\otimes2}_{m-1})\Lambda_{m-1}\cdots\Lambda_1(g_0^{\otimes2})$ between the states with first bits $\epsilon$ and $\epsilon'$, restricted to intermediate states of class $h$. By that proposition $C_h=\frac12\sum\mathsf M_{\epsilon\epsilon'}$ and, for $h=0$, the reverse product $R_0=\prod N_k\prod\bar z_k$ is $\frac12\sum(-1)^{\epsilon+\epsilon'}\mathsf M_{\epsilon\epsilon'}$; for $h\ne0$ the latter vanishes. Our sum is $\ii\gam_{0m}\cdot2\mathsf M_{c_0,1-c_m}$. As $\mathsf M$ is symmetric under flipping both indices and $\gam_{m0}=(-1)^{c_0+c_m}\gam_{0m}$, this equals $\ii C_h\gam_{0m}-\ii R_0\gam_{m0}$. Theorem~\ref{thm:law} follows. \qed

The two strands of \Cref{\S7.3} are therefore literal: in the balanced gauge the doubled path is traversed by two successive sweeps, and the boundary condition selecting their orientation is that each sweep must begin where the endpoints actually are.

\paragraph{Checks.} The script \repo{checks/lawproof.py} verifies the auxiliary algebra, its agreement with the original recursion and its invariance for $m\le4$, the classification of Lemma~\ref{lem:shapes} for $m\le6$, Lemma~\ref{lem:sign}, and the final summation.

\parthead{II}{Directed periods}
\section{Partial Fourier symmetry}\label{sec:fourier}

The transformation of $D_h$ by fourth roots of unity suggests that each axis carries a hidden $\Z/4$ grading. This section identifies it with the Fourier--Mukai transform on that axis. Throughout, $Z$ is directed along a path or a cycle: $z_k=Z_{k,k+1}\ne0=Z_{k+1,k}$. We attach to edge $k$ a variable $t_k$, give the arrows on it the factor $t_k$ and the entry $z_k$ the factor $t_k^2$, and work over $\C[[t_k]]$. For a monomial with even exponents, its \emph{grade} $\nu\in\mathbb N^{E}$ records half of each exponent; the corresponding order in the parameter $s$ of \cite{C} is $2|\nu|$.

\subsection{The kernel}
Fourier transforms on all axes at once preserve $(K,D)$ and were extended to the curved model in \cite{split,dual}. A transform on one axis was treated in \cite{pskew} for purely skew coupling. The following kernel handles simultaneous $K$ and $D$.

Let $y$ be the coordinate on the transformed axis, $z$ the dual coordinate and $x=(x_i)$ the others. Write $k_0=K_{yy}$, $\kappa_i=K_{yi}$, $d_i=D_{yi}$ and $K_x,D_x$ for the remaining blocks. On the Poincaré line $\cP^{\varsigma}$, $\varsigma=\pm1$, with antiholomorphic connection $\bar\partial_y+\varsigma z$, $\bar\partial_z+\varsigma y$, let the source algebra act from the left and the target algebra from the right through
\[
\hat y=y,\quad \hat x_L=x+\tfrac12D_xP_x-d\,P_y,\qquad \hat z=z,\quad \hat x_R=x-\tfrac12D_xP_x+d'P_z,
\]
and take the connection
\begin{align*}
\mathcal Q_y&=\bar\partial_y+\varsigma z+k_0P_y+\kappa\cdot P_x,\qquad
\mathcal Q_z=\bar\partial_z+\varsigma y+k_0P_z-\varsigma\,d\cdot P_x,\\
\mathcal Q_i&=\bar\partial_i+(K_xP_x)_i+\kappa_iP_y-\varsigma d_iP_z .
\end{align*}

\begin{lemma}\label{lem:kernel}
Put $\kappa'=-\varsigma d$ and $d'=\varsigma\kappa$. The two actions commute and realize the Moyal products for $D$ and $D'$. The connection satisfies the Leibniz rule for $K$ on the left and for $K'$ on the right, and $\mathcal Q^2$ is the difference of the scalar curvatures attached to $D$ and $D'$. In complex coordinates $Z'_{yi}=\ii\varsigma Z_{yi}$ and $Z'_{iy}=-\ii\varsigma Z_{iy}$.
\end{lemma}
\begin{proof}
Direct evaluation of commutators, using $[P_a,a]=1$. For instance $[\mathcal Q_z,\hat x_{L,j}]=\varsigma d_j-\varsigma d_j=0$ and $[\mathcal Q_y,\mathcal Q_j]=d_j$.
\end{proof}

As in \cite{split}, for any input with defect $R$ the transformed operator squares to $-B_{D'}+\rho(R)$, and fibrewise homological perturbation turns this into a formal map between the Kuranishi equations of source and target, $r'(f(b))=L(b)\,r(b)$, whose linear part is the action of the ordinary transform on $\Ext^\bullet$. We rely on that construction, applied to one axis at a time.

\subsection{Action on the half cube}
On one curve with $L=\cO(0)$, the Poincaré transform, followed for a suitable point $a$ of order two by translation by $a$ and twisting by $\cP_a$, sends $L^{\pm1}$ to $L^{\mp1}$, shifted by $c-1$, and maps each channel to its own dual: $x\mapsto\theta y$, $y\mapsto-\theta^{-1}x$, $u\mapsto-u$ \cite{cyclic}. Write $\Phi_j$ for this operation on axis $j$ with $\varsigma=1$. For $j\ne l$ the composite $\Phi_j\Phi_l[1]$ preserves $F$. So does inversion $\iota_k$ on a single axis, under which $x$ is even and $y,u$ are odd.

Let $\Gamma=\{\alpha\in(\Z/4)^n:\sum_k\alpha_k\text{ even}\}$. To $\alpha\in\Gamma$ associate some composite $\Psi_\alpha$ of the operations $\Phi_j\Phi_l[1]$ and $\iota_k$ in which axis $k$ occurs $\alpha_k$ times modulo four, an inversion counting twice. It multiplies $Z_{ab}$ by $\ii^{\alpha_a-\alpha_b}$.

\begin{lemma}\label{lem:chars}
$\Psi_\alpha$ multiplies the diagonal class $\eps_T\gam_{ab}u_au_b$ by $\ii^{\langle\alpha,q\rangle}$, where $q\in(\Z/4)^n$ has $q_a=1$, $q_b=-1$, $q_k=2$ for $k\in T$ and $q_k=0$ otherwise.
\end{lemma}
\begin{proof}
At each vertex the transform multiplies the coefficient of $u_au_b$ by a scalar and moves it to the vertex with the bits $c_k$, $\alpha_k$ odd, flipped. Because it intertwines the curvatures $\mu_Z$ and $\mu_{Z'}$ for all $Z$, the class $\gam_{ab}$ goes to $\ii^{\alpha_a-\alpha_b}\gam_{ab}$. Moving the argument multiplies $\eps_k$ by $(-1)^{\alpha_k}$. The two representatives of one class on $\cV$ \Cref{(4)} have charges differing by $(2,\dots,2)$, which is orthogonal to $\Gamma$.
\end{proof}

\subsection{Invariance of the leading solution}
Compose $\Psi_\alpha$ with $t_k\mapsto\rho_kt_k$, where $\rho_k^2=\ii^{-(\alpha_k-\alpha_{k+1})}$. The composite $\widetilde\Psi_\alpha$ fixes the leading periods $\sum_kt_k^2z_k$.

\begin{proposition}\label{prop:inv}
Let $\delta=\sum_kU_k$ solve the quartic equations on $C_n$, $n\ge5$, with $\Theta=1$, and let $\alpha\in\Gamma$. For a suitable choice of the square roots $\rho_k$, the transform of $\sum_kt_kU_k$ under $\widetilde\Psi_\alpha$ equals $\sum_kt_kU_k$ up to rescaling of the vertices.
\end{proposition}
\begin{proof}
Let $\delta'$ be the rescaled transform. It solves the primary equation for the same periods. The transform $\Phi_v$ interchanges the two flow classes at $v$, but only the sum matters here. By naturality the quartic output of $\delta'$ is the transform of the output of $\delta$. The latter is $\xi_v\gam_{v-1,v+1}$ on each chord, and by Lemma~\ref{lem:chars} the factors $\ii^{\alpha_{v-1}-\alpha_{v+1}}$ and $\rho_{v-1}^2\rho_v^2$ cancel. So $\delta'$ has the same quartic output. By \Cref{Lemmas 4.1, 4.2} it has $\Theta=1$ and the same amplitude $x_v$ at every cherry.

The ratio of $\delta'$ to $\delta$ is then a $\C^\times$-valued cocycle on $X_{C_n}$ with trivial holonomy around all squares and all cherry loops. Pull it back to the cover of $X_{C_n}$ with vertex set $\F_2^{E}$, in which $X_{C_n}$ is the quotient by translation by $\mathbf 1$. Upstairs these loops are all the two-dimensional faces of the cube $[0,1]^E$, so the cocycle is the coboundary of a function $\phi$, and $\phi(\,\cdot+\mathbf1)/\phi$ is a constant $\pm1$. Replacing one $\rho_k$ by $-\rho_k$ reverses this constant.
\end{proof}

On an open path every cocycle with trivial holonomy around squares and cherry loops is a coboundary, with no sign to adjust. For paths with at least four axes, however, the quartic output does not determine this holonomy, because of the further moduli mentioned in Remark~\ref{rem:seam}. Read on flow classes, $\Phi_v$ exchanges $h_v=1$ and $h_v=-1$, and a short computation with Lemma~\ref{lem:chars} shows that the pair of functions $c\mapsto\ii X_v\ii^{-c_v}\gam_{ab}(c)$, $c\mapsto\ii Y_v\ii^{c_v}\gam_{ab}(c)$ is invariant under the compensated transforms exactly when $X_v=\ii Y_v$.

\subsection{The selection rule}
For a grade $\nu$ define its \emph{charge} $\chi(\nu)\in(\Z/4)^n$ by $\chi_k(\nu)=\nu_k-\nu_{k-1}$, indices modulo $n$ on $C_n$ and with $\nu_{-1}=\nu_m=0$ on a path. The monomial $t^{2\nu}$ is multiplied by $\ii^{-\langle\alpha,\chi(\nu)\rangle}$ under $\widetilde\Psi_\alpha$.

Call a solution of the Maurer--Cartan equation over $\C[[t_k]]$, or an approximate solution over a quotient by a monomial ideal, \emph{equivariant} if its gauge class and its period series are fixed by $\widetilde\Psi_\alpha$ for all $\alpha$ in a generating set of $\Gamma$.

\begin{theorem}[selection rule]\label{thm:select}
Let an equivariant approximate solution have vanishing curvature in all grades below $\nu$. Then its curvature in grade $\nu$ is a multiple of the single class $\eps_T\gam_{pq}u_pu_q$ determined by
\[
\chi_p(\nu)=1,\qquad \chi_q(\nu)=3,\qquad T=\{k:\chi_k(\nu)=2\},
\]
and vanishes if $\chi(\nu)$ has any other shape. In particular $|T|$ is even.
\end{theorem}
\begin{proof}
The class of the leading obstruction depends only on the gauge class of the approximate solution and is transported by $\widetilde\Psi_\alpha$. By Lemma~\ref{lem:chars} a component of charge $q$ survives only if $\chi(\nu)-q$ is orthogonal to $\Gamma$, that is $0$ or $(2,\dots,2)$. Both alternatives describe the same class. Since $\sum_k\chi_k=0$, the two odd entries are $1$ and $3$ and $|T|$ is even.
\end{proof}

The same rule constrains the corrections $\Delta Z_{pq}$ that may be added in grade $\nu$: they require $\chi(\nu)=e_p-e_q$, or $e_p-e_q+(2,\dots,2)$, which is possible only when no coordinate of $\chi(\nu)$ vanishes. Terms on active edges are removed by rescaling arrows. For a term $U_eU_f\,\eps_S$ along a matching in a grade with odd exponents at $e$ and $f$, the factors $U_e,U_f$ transform like the leading arrows, so $\chi$ of the remaining even part must equal $2$ on $S$ and $0$ elsewhere, up to replacing $S$ by its complement.

\paragraph{Existence of equivariant lifts.} If an equivariant partial solution extends by one further grade, for prescribed equivariant period corrections, its extensions modulo gauge form an affine space on which the operations $\widetilde\Psi_\alpha$ act affinely. The notes \cite[\S7]{dual} and \cite{cyclic} obtain invariant extensions in this situation by averaging, for a cyclic group generated by the transform on all axes. Applying the same procedure to $\Gamma$ requires that the chosen operations induce an action of a finite group on these affine spaces, which holds for the formal Kuranishi equation after the straightening argument of \cite{cyclic} provided the linear parts generate a finite group. We have not verified the details for $\Gamma$ on $C_n$. The conclusions of \S\ref{sec:directed} that invoke Theorem~\ref{thm:select} at all orders are conditional on it. The obstruction found in \S\ref{ssec:ten} is computed directly and does not depend on it.

\begin{remark}
The rule explains several observations of \Cref{\S7}. Only even $|T|$ occur in \Cref{Proposition 7.4}. Terms with a single factor $\eps_v$, which are what the moduli move, never appear in an equivariant solution when $n$ is even (for odd $n$ they may appear through their complementary representative); where such terms showed up in higher pure operations they depended on the order of contraction. For nondirected $Z$ the entry $\bar z_k$ transforms oppositely to $z_k$ and no compensation exists.
\end{remark}

\section{How far directed periods lift}\label{sec:directed}

\subsection{The admitted obstructions}
On $C_n$ a diagonal class on a chord $\{a,b\}$ is closed under $[\delta,-]$ only if $T$ is empty or is the interior of one of the two arcs \Cref{Theorem 3.6}. In the multigraded setting the same restriction applies in each grade.

\begin{lemma}\label{lem:bianchi}
Write $\mu\in\mathbb N^E$ for exponent vectors of the $t_k$. If the curvature vanishes in every grade strictly below $\mu+e_f$ except $\mu$, then its component $r_\mu$ satisfies $[U_f,r_\mu]=0$.
\end{lemma}
\begin{proof}
In the Bianchi identity $l_2(b,r)+\tfrac12l_3(b,b,r)+\dots=0$ of the transferred structure, every other term in degree $\mu+e_f$ involves the curvature in a grade below $\mu+e_f$ different from $\mu$.
\end{proof}

If all entries of $\mu$ are even, then $\mu+e_f$ has a single odd entry, so $\mu$ is the only grade of its order below $\mu+e_f$ that can carry diagonal curvature. Once the matching terms of that order have been cleared, the lemma applies for every edge $f$ and $r_\mu$ is closed under $[\delta,-]$.

\begin{proposition}\label{prop:pattern}
Let $\nu$ be a grade on $C_n$ whose support is a proper arc, and suppose the class admitted by Theorem~\ref{thm:select} is a nonzero element of $O_n$ on the chord from $a$ to $b=a+L$, the arc from $a$ to $b$ lying in the support. Then $L\ge3$ is odd, $\nu_k\equiv0\pmod4$ outside the chord, and inside the chord, for $0\le i<L$,
\[
\nu_{a+i}\equiv\begin{cases}1,3,1,3,\dots,1& \text{for the positive class }\eps_{\{a+1,\dots,b-1\}}\gam_{ab},\\ 3,1,3,1,\dots,3&\text{for the negative class }\eps_{\{a+1,\dots,b-1\}}\gam_{ba}.\end{cases}
\]
The least orders are $4L-2$ and $4L+2$ respectively.
\end{proposition}
\begin{proof}
Outside the support $\chi=0$, so the admitted representative has $T$ inside the arc and $\chi=0$ off $[a,b]$. Reading off $\nu_k=\sum_{j\le k}\chi_j$ gives the pattern, and returning to $0$ after $b$ forces $L$ odd.
\end{proof}

Except where stated otherwise we consider only grades with connected support. In a grade with disconnected support the two groups of arrows and insertions act on disjoint sets of axes, and we expect no contribution; in the one instance we computed, $(1,1,0,2)$, there is none. Among grades winding around the whole of $C_6$ the first that admits an obstruction has order $22$. Grades whose support contains only the complementary arc, such as $(0,2,4,3,3,3)$ on $C_6$, are of a similar kind and are not covered by Proposition~\ref{prop:pattern}.

\begin{center}\small
\begin{tabular}{@{}clll@{}}\toprule
order&grade&class&status\\\midrule
$\le8$&$(1,\dots,1)$, $(3)$&means only&no obstruction possible\\
10&$(1,3,1)$&positive, $L=3$&nonzero; removable (\S\ref{ssec:ten})\\
12&$(3,3)$&reverse mean, $L=2$&nonzero; absorbed by $\Delta Z$\\
12&$(1,1,3,1)$, $(1,3,2)$&not closed&excluded by Lemma~\ref{lem:bianchi}\\
14&$(3,1,3)$&negative, $L=3$&open\\
14&see below&$H^2(X_{C_n})$&open\\
18&$(1,3,1,3,1)$; $(1,7,1)$, \dots&positive, $L=5$; $L=3$&open\\\bottomrule
\end{tabular}
\end{center}

An admitted matching term can represent a class in $H^2(X_{C_n})$ only if the matching complex on the edges leaving $S$ has a cycle \Cref{Proposition 3.1}. Enumerating connected grades for $6\le n\le10$, the first candidates occur at order $14$, for example with $S=\{a,a+3\}$ and exponent vector $(5,4,5)$ on the edges between them. Without the connectedness assumption the rule alone would admit a candidate at order $10$ on $C_6$.

\begin{corollary}\label{cor:eight}
Subject to the existence of equivariant lifts, for every $n\ge6$ and every directed $Z$ on $C_n$ the Maurer--Cartan equation is solvable through order eight, the only period corrections being forward entries $\Delta Z_{ab}$ in the grade with one pair on each edge between $a$ and $b$.
\end{corollary}
\begin{proof}
Let $|\nu|\le4$. For connected support the only admitted diagonal classes are forward means along intervals of ones and reverse means on single edges, the latter removable by rescaling arrows. For disconnected support an admitted class with $T\ne\varnothing$ requires a single edge carrying two pairs and a separate interval of ones; then $T$ consists of the two ends of that edge, which for $n\ge6$ is not the interior of either arc. For matching terms the even part has at most three pairs, so again $S$ consists of the two ends of one edge, and the two edges leaving $S$ span a single square.
\end{proof}

This accounts for the vanishing observed at order six in \Cref{\S7.5}. The same symmetry that explains it permits an obstruction at order ten.

\subsection{The obstruction at order ten}\label{ssec:ten}
We computed the component in grade $(1,3,1)$ on an open path of length three in the numerical Dolbeault model, separately for each grade and including the full Moyal expansion and all insertions. In every lower grade, means were cancelled by $\Delta Z$, terms on active edges and matchings by arrow corrections, and the gauge-dependent single-$\eps$ terms by adjusting moduli.

\begin{enumerate}[label=(\alph*)]
\item The result is a nonzero multiple of $\eps_1\eps_2\gam_{03}$, the class predicted by Theorem~\ref{thm:select}. It is unchanged when the order of contraction is reversed.
\item By homogeneity it is proportional to $z_0z_1^3z_2$. As a function of the two binary choices of cherry amplitudes at axes $1$ and $2$ it is a $2\times2$ array of rank one, for instance $\bigl(\begin{smallmatrix}120.0&-161.3\\-182.3&244.9\end{smallmatrix}\bigr)\ii$ in one instance. In this instance no choice of branches removes it.
\item Adding a reverse entry $\Delta Z_{21}=\omega$ in grade $(0,3)$, which Theorem~\ref{thm:select} admits, and compensating the arrows on that edge changes the obstruction linearly in $\omega$. The slope is the one predicted by \Cref{Proposition 7.4}, $-\rho_1\rho_2\sqrt{S_0S_2}$ in the normalization used there. One value of $\omega$ cancels the obstruction and disturbs no other grade below $(1,3,1)$.
\end{enumerate}
The sparse lift of \cite[\S9]{Q}, governed by a similar congruence coming from rotations of square curves, reaches order nine, and in that setting the same grade was analysed for pure swaps on the middle edge in \cite{ac}.

Two further runs agree with the table. On a single cherry the reverse mean appears in grade $(3,3)$ and nothing appears on the chord in the excluded grades $(1,2)$, $(2,1)$, $(2,2)$. In grade $(1,1,3,1)$, after the obstruction in $(0,1,3,1)$ has been cancelled as in (c), the output vanishes.

\subsection{The control problem}
Call an admitted correction $\Delta Z_{ij}$ in a grade $\nu'$ with $|\nu'|\ge2$ a \emph{control}. A control on an active edge is free, because its own curvature is absorbed by the arrows. To lift to all orders one would assign to each obstructed grade $\nu$ a control in some $\nu'<\nu$ that moves the obstruction in $\nu$ to first order, injectively and compatibly with the partial order on grades.

\begin{proposition}\label{prop:control}
Let $\nu$ carry a positive obstruction on a chord of length three starting at $a$, and put $\nu'=\nu-e_a-e_{a+2}$. Then $\Delta Z_{a+2,a+1}$ is an admitted control in grade $\nu'$, the assignment $\nu\mapsto\nu'$ is injective, and the induced change of the obstruction in grade $\nu$, per unit of control, is $-\rho_{a+1}\rho_{a+2}\sqrt{S_aS_{a+2}}$ in the normalization of \Cref{Proposition 7.4}.
\end{proposition}
\begin{proof}
$\chi(\nu')=\chi(\nu)-(e_a-e_{a+1})-(e_{a+2}-e_{a+3})=e_{a+2}-e_{a+1}$. The difference $\nu-\nu'$ consists of one pair on each outer edge, so each endpoint of the chord is visited twice and, by \cite[\S3.3]{Q}, these pairs enter as arrows. The control acts through the arrow corrections on the middle edge that compensate it, which are the derivative in $\bar z_{a+1}$ of the leading arrows. The response is therefore the part of Theorem~\ref{thm:law} linear in $\bar z_{a+1}$.
\end{proof}

This was confirmed numerically for $\nu=(1,3,1)$. When $\nu$ has an entry $4,8,\dots$ just outside the chord, as in $(1,3,1,4)$, the support of $\nu'$ is disconnected and the scheme is only formal. Beyond this family the picture is incomplete.
\begin{itemize}
\item \emph{Negative obstructions.} By \Cref{Proposition 7.4} the doubled path never produces a negative class. For $\nu=(3,1,3)$ the only controls on active edges in grades with connected support are reverse entries on an outer edge in grade $(3)$, and the corresponding responses, of order eight, have not been computed. The reverse entry $(3)$ on an edge is moreover already used by the positive obstruction centred on that edge.
\item \emph{Longer chords.} For $(1,3,1,3,1)$ the only such controls are the two reverse entries consumed at order ten, and the transfer law gives a response only at second order, in their product. The analogue of Proposition~\ref{prop:control}, with one reverse control spanning an interior interval and one pair on each remaining edge of the chord, is unavailable: for the interval from the first to the fourth interior axis the control would sit in grade $(0,3,1,3,0)$, which admits none.
\item \emph{Controls on chords.} Counting chords as well, admitted controls far outnumber admitted obstructions. In grade $(1,3,1)$, however, forward controls $\Delta Z_{03}$ and $\Delta Z_{02}$ have no effect in computation, as the support theorem \cite[\S3.3]{Q} predicts when an endpoint is visited at most twice.
\end{itemize}

\paragraph{Conclusion.} Directed periods do not lift automatically. Fourier symmetry confines the obstructions to a sparse and explicitly listed set of grades, one scalar obstruction per grade, and the first of these can be cancelled. Whether all can is a definite linear-algebraic question about the responses listed above. A positive answer, extended to the diagonal entries of $Z$ which the symmetry leaves untouched, would give loci of dimension up to $2n$ in $D(n,n)$ for every $n$.

\paragraph{Checks.} \repo{checks/fourier.py} verifies Lemmas~\ref{lem:kernel} and~\ref{lem:chars}, Proposition~\ref{prop:inv} on $C_6$ using the tensor signs of \cite{cyclic}, Proposition~\ref{prop:pattern} and the enumerations of this section. \repo{checks/multigrade.py} contains the solver and the computations of \S\ref{ssec:ten}.

\parthead{III}{Routes toward full domains}
\section{Denser graphs on five axes}\label{sec:dense}

By \Cref{\S9.3} a supplied locus of dimension $d\ge22$ in the domain $D(5,5)$ of split Gaussian tenfolds would, with a certified conormal, settle all abelian varieties of dimension at most seven with an action of $\Q(\ii)$, and $d=24$ would settle all Gaussian Weil eightfolds. This section, summarizing \cite{Ndense}, asks whether graphs denser than $C_5$ can get there.

\subsection{Budget}
A graph with $|E|$ edges carries $5+2|E|$ active period coordinates. Scalar phases exist on $19$ of the $21$ connected graphs on five vertices, all but $K_5$ and $K_5-e$, so at most $21$ coordinates are active and the rest must come from moduli. The example proposed in \Cref{\S11}, a triangle with a pendant path, has a diagonal obstruction space of dimension six; dimension four with $b_2(X_\Gamma)=0$ occurs for the triangle with two pendant edges and for the house graph. Whenever one axis is joined to all others the diagonal obstruction space vanishes.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
graph&$|E|$&active&$b_1$&$b_2$&$\sum_h\dim O_h$&bound\\\midrule
$C_5$&5&15&5&0&10&20\\
triangle + path of length 2&5&15&9&0&6&19\\
$C_4$ + pendant edge&5&15&9&0&8&20\\
triangle + two pendant edges&5&15&13&0&4&18\\
house&6&17&9&0&4&18\\
$K_{2,3}$&6&17&10&1&6&19\\
two triangles sharing a vertex&6&17&13&0&0&20\\
$K_4$ + pendant edge&7&19&17&0&0&16\\
$K_5$ minus two adjacent edges&8&21&14&1&0&16\\
wheel $W_4$&8&21&11&2&0&14\\\bottomrule
\end{tabular}
\end{center}

\subsection{The cubic term on a star}
With three edges at an axis $v$ one needs line bundles of degree two, whose four channels are the eigenlines of $E[2]$. The cubic operation on three distinct edges at $v$ then lands in the fourth channel \cite[\S2]{Q}. Its vanishing is necessary whatever is added at order two.

The three flips divide $\cV$ into two orbits of eight vertices. On each orbit the twelve pairs of opposite words fall into four classes according to which steps are swaps.

\begin{proposition}[{\cite[Prop.~3.1]{Ndense}}]\label{prop:quat}
On each orbit the cubic equations are equivalent to
\[
t\cdot p=0,\qquad h_0t+p\times t=0
\]
together with the same system for a second vector $t'$ with $t'_mt_m=\tau_m$. Here $h=(h_0,p)\in\C^4$ is built from the weights and the three cherry invariants $\Theta_m$, the vector $t\in\C^3$ depends on two further moduli, and $\tau_m$ are products of elliptic constants with $\sum_m\tau_m=0$.
\end{proposition}

In quaternionic language $(\,h_0-\ii\,p\cdot\boldsymbol\sigma)(t\cdot\boldsymbol\sigma)=0$. For $h\ne0$ a solution $t\ne0$ exists exactly when $\sum h_k^2=0$; it is then unique up to scale and isotropic, and the admissible $h$ fill a plane. Three consequences follow. Opposite words never cancel in pairs on one star. The ratios $(t_m/t_0)^2$, characters of the torus of phases up to constants, are frozen at values independent of $Z$. And $Z$ must satisfy one trilinear equation per orbit.

That equation has a chiral form. If the three $\Theta_m$ are equal and $\pm1$, the two orbits require $\prod_mZ_{vl_m}\pm\prod_mZ_{l_mv}=0$. On the wheel $W_4$ all invariants are frozen and every star at the hub is of this kind. Then two spokes must carry only outgoing and two only incoming periods, so there is no solution in which some spoke carries both. The locking that tames the quartic term thus makes the cubic term rigid. Neither another choice of channels nor inversion nor an automorphism of order four removes it.

\subsection{The bound}
\begin{theorem}[{\cite[Thm.~1, Cor.~2]{Ndense}}]\label{thm:twenty}
Let $\delta$ be a sum of scalar arrows along a connected graph $\Gamma$ on five axes, nonzero on every arrow, in fixed orthogonal channels, solving the primary equation. The locus where the cubic term vanishes has dimension at most $2|E|+b_1(X_\Gamma)-B-\sigma$, where $B$ is the rank of the group of frozen characters and $\sigma$ counts consumed weight ratios. Adding the five diagonal coordinates, the total is at most $20$ for every $\Gamma$. Any formal family of solutions in these channels through such a point moves the periods in at most that many directions.
\end{theorem}

The proof combines the count of frozen characters with a fibre bound for the trilinear equations and an exact computation of $B$ and $\sigma$ on all $19$ graphs. Only cubic equations are used, and every surviving modulus is charged as a period direction, so the bound is generous. Numerically, the quartic equations alone are solvable on all $19$ graphs, but joint solutions of the cubic and quartic equations at generic $Z$ were found only on $C_4$ with a pendant edge, giving $d=15$. Directing all edges adds one more graph at about $d=11$.

Alternatives that avoid denser support, such as delayed arrows on chords or moving the choice of sections, promise a few dimensions at most on present evidence \cite[\S6]{Ndense}. Degenerate leading data, in which some weights vanish or arrows enter at different orders, are not covered.

\section{Matrix phases and the four-channel bound}\label{sec:matrix}

The budget of \Cref{Theorem 9.3}, taken from \cite[\S6]{Ntransfer}, would turn one uniform construction with codimension $c(n)=\alpha n^2$ in $D(n,n)$ into every signature over $\Q(\ii)$, provided conormals are certified and $\alpha<1/4$; starting from $D(3,3)$ the numerical threshold is about $0.18$. Mutual completion of two partial loci \Cref{Theorem 9.3(c)} relaxes this to $\alpha<1/2$. With two coordinates per edge, even the weakest of these asks for more than about $n^2/4$ edges. This section summarizes \cite{Nmatrix}.

\subsection{What matrix phases achieve}
Recall from \Cref{Remark 3.5} that after the rescaling of \S\ref{ssec:gauge} the square equations ask for a sign $-1$ exactly when both steps are jumps.

\begin{proposition}[{\cite[\S2]{Nmatrix}}]\label{prop:phases8}
In $H^2(X_\Gamma,\Q/\Z)$ the obstruction to scalar phases is $\frac14\sum\eta_{ab}\cup\eta_{cd}$, summed over pairs of edges that cross in tensor order, where $\eta_{ab}$ is the cocycle $\eps_a$ on the edge $\{a,b\}$. Every outerplanar graph therefore admits explicit scalar phases in the eighth roots of unity.
\end{proposition}

For complete graphs, Clifford solutions exist in size $2^{\lfloor(n-2)/2\rfloor}$ once adjacent edges are left unconstrained. A refined scheme also cancels all cubic star terms on every graph, and on $K_5$ with the four channels of $E[2]$ it solves the pure equations through order four. The traceless quartic obstructions known from \cite[\S5.2]{Q} do not appear there, though this scheme fails the sufficient test of \cite[\S7.3]{Q} at order five.

\subsection{The repeated cubic term}
A different cubic term stops the construction. Consider words using an edge $\{v,a\}$ twice and an edge $\{v,b\}$ once. Their output is an arrow along $\{v,b\}$ times $u_a$. Let $x_i,y_i$ and $x_j,y_j$ be the channels of the two edges at $v$, $f_{ij}=h(x_iy_j)$, and
\[
U^+_{ij}=p_+(x_jf_{ii}-x_if_{ji}),
\]
$p_+$ the projection to holomorphic sections. The words in which the doubled edge is traversed back and forth contribute a multiple of $U^+_{ij}$ whose matrix factor is the identity. No choice of matrix phases touches it.

\begin{theorem}[{\cite[Thm.~4.3]{Nmatrix}}]\label{thm:four}
Let $M$ be a line bundle of degree $N\ge1$ on an elliptic curve and $x_1,\dots,x_r\in H^0(M)$, $y_1,\dots,y_r\in H^1(M^{-1})$ harmonic with $\langle x_iy_j\rangle=\delta_{ij}$. If $U^+_{ij}=0$ for all $i\ne j$, then $r\le4$.
\end{theorem}
\begin{proof}
Let $\nabla$ be the Chern connection, $\bar\partial\nabla x=\lambda x$. Both $x_if_{ji}-x_jf_{ii}$ and $\nabla x_j/\lambda$ have $\bar\partial$ equal to $x_j$ and no harmonic part, so they agree. Hence $x_i$ and $x_j$ have no common zero, since at a common zero of order $o=\operatorname{ord}x_j\le\operatorname{ord}x_i$ the right side would vanish to order at least $o$ and the left to order $o-1$. For distinct $i,j,k$,
\[
(x_k\nabla x_j-x_j\nabla x_k)/\lambda=x_i\,(x_kf_{ji}-x_jf_{ki}).
\]
The Wronskian on the left is a nonzero section of $M^2$, so the bracket is holomorphic and $\operatorname{div}x_i\le\operatorname{div}\operatorname{Wr}_{jk}$. The $r-2$ divisors for $i\notin\{j,k\}$ are disjoint, whence $(r-2)N\le2N$.
\end{proof}

The identity $\nabla x_j/\lambda=x_if_{ji}-x_jf_{ii}$ is taken from \cite{polar}. Equality holds for the four eigenlines of $E[2]$ when $N=4$.

\begin{corollary}[{\cite[Thm.~A]{Nmatrix}}]\label{cor:four}
Suppose each vertex carries a multiplicity space, each edge uses one fixed pair of channels, biorthogonal to those of the other edges at a shared axis, both loop products on each edge are nonzero scalars, and the pure cubic term vanishes. Then every axis has degree at most four, $|E|\le2n$, and at most $5n$ leading period coordinates occur, independently of the multiplicities and of the degrees of the line bundles.
\end{corollary}

The extraction of $U^+_{ij}=0$ from the cubic equation is carried out in \cite[Lemma 4.2]{Nmatrix}, also when $\{a,b\}$ is an edge. Corrections at order two are excluded. In a single block a diagonal correction can absorb the component of $U^+_{ij}$ along $x_j$; we have not determined how much of the bound survives when such corrections are allowed globally.

\subsection{Consequences}
Behind this barrier lies a softer one. For matrix coefficients the obstruction space is $O_\Gamma$ plus a part with values in traceless endomorphisms, and $b_2(X_{K_n})=\binom n2(n^2-7n+11)$ for $n\ge8$, against $b_1=n(n-2)$. For any connected graph with $m$ edges, $b_2\ge2m(m-3n)$.

A half-cube construction meeting the budget must therefore abandon one of these features: a single fixed channel per edge; nonvanishing of both loop weights; vanishing of the pure cubic term; or the identification of the dimension of the locus with the number of leading coordinates. The last is the least explored. An exactly linear family over a connected sparse support would be Zariski dense \cite[\S11.11]{Q}, but every known solution generates the missing entries at higher order.

\section{Hyperkähler manifolds and stability conditions}\label{sec:stable}

A series of preprints released on 2 January 2027 classifies compact irreducible hyperkähler manifolds up to deformation \cite{XX} and constructs Bridgeland stability conditions at large volume on every smooth projective variety \cite{XVIII}. We assess what this changes for Weil classes. Details are in \cite{Nstable}.

\subsection{No hyperkähler source beyond fourfolds}
Markman's proof for sixfolds \cite{M1} deforms the Orlov transform of a pair of sheaves on the Jacobian of a genus-three curve and uses no hyperkähler geometry. Hyperkähler varieties enter the earlier proofs for fourfolds. That this route stops at fourfolds is forced by representation theory, independently of any classification.

\begin{theorem}[{\cite[Thm.~A]{Nstable}}]\label{thm:k3}
Let $n\ge3$ and let $A$ be an abelian $2n$-fold of Weil type with Hodge group $\SU(n,n)$. Let $M$ be a polarizable Hodge structure such that the derived Lie algebra of $\Hg(M)$ acts faithfully on a sum of Hodge structures of K3 type in the tensor category generated by $M$. Then the derived Lie algebra of $\Hg(H^1(A)\oplus M)$ is the product of the two factors. In particular $A$ shares no isogeny factor with any Kuga--Satake variety or intermediate Jacobian built from $M$.
\end{theorem}
\begin{proof}
Otherwise $\lie{su}(n,n)$ acts nontrivially on some structure $T$ of K3 type through the Hodge circle of $A$, which has weights $\pm1$, each $n$ times, on the standard module $W$. An irreducible module whose weights span an interval of length four has top weight of multiplicity at least $\binom n2$. One of span two has top multiplicity $n$, and in a constituent of $T$ it is tensored with a factor that shifts one of its extremes to $\pm2$. Either way $h^{2,0}=h^{0,2}=1$ is contradicted.
\end{proof}

For $n=2$ the module $\wedge^2W$ survives, which is the isomorphism $\lie{su}(2,2)=\lie{so}(2,4)$ behind the fourfold proofs. For $b_2\ge5$ the classification was known before; \cite{XX} newly excludes $b_2\in\{3,4\}$ in the remaining dimensions, where a hypothetical manifold would have a polarized period domain of dimension at most one. Mechanisms in which a hyperkähler variety is auxiliary and its periods are not tied to those of $A$ are affected by neither.

\subsection{Stability conditions and secant classes}
Stability conditions on $E^n$ have been available since \cite{Liu}, every numerical stability condition on an abelian variety is geometric \cite{FLZ}, and existence on all smooth projective varieties was deduced from the case of $E^n$ in \cite{Li26}. To this \cite[Thms.~32.1, 34.1]{XVIII} adds full numerical support at large volume and a comparison with slope stability. Its Hodge--Riemann relations on $\Ext$ groups are proved for theories that geometrically have $h^{1,0}=0$ and $h^{2,0}=1$.

Let $v_\lambda=\lambda e^{\zeta\theta}+\bar\lambda e^{\bar\zeta\theta}$ be a secant class on an abelian $n$-fold and $Z_\tau(v)=-\int e^{-\tau\theta}v$ for $\tau\in\HH$.

\begin{proposition}[{\cite[Thm.~B]{Nstable}}]\label{prop:secant}
The polynomial $\tau\mapsto Z_\tau(v_\lambda)$ has $n$ distinct roots on the real projective line. The class $v_\lambda$ satisfies the interlacing condition of \cite{Li25} for every pencil, and its discriminant is positive. For independent $v_\lambda,v_\mu$ in one secant plane,
\[
\operatorname{Im}\bigl(Z_\tau(v_\lambda)\overline{Z_\tau(v_\mu)}\bigr)\propto\operatorname{Im}(\lambda\bar\mu)\bigl(|\zeta-\tau|^{2n}-|\bar\zeta-\tau|^{2n}\bigr),
\]
so their charges are never aligned in $\HH$.
\end{proposition}

Numerical tests attached to stability thus neither exclude nor select secant classes.

\subsection{Aligned seeds}
At the centre $\tau=\ii$ all constituents of the half cube have the same phase. Call a sum of shifted box products on $E_1\times\dots\times E_n$ \emph{aligned} if this holds for a product of central charges. Recording on each axis the ratio $u_i\in S^1$ of the two coordinates of a constituent in the eigenbasis of the secant, membership of the total class in the secant plane becomes the vanishing of the moments $\sum_x\mu_x\prod_{i\in J}u_i(x)$ for $\varnothing\ne J\subsetneq[n]$.

\begin{proposition}[{\cite[Thm.~C]{Nstable}}]\label{prop:aligned}
An aligned seed has at least $n$ constituents. With exactly $n$ they form a rotated regular $n$-gon, which for $n\ge2$ is possible over $\Q$ only for $n\in\{2,3,4,6\}$.
\end{proposition}

An aligned seed with eight constituents, drawn from four states per axis, exists at $n=5$ for $\Q(\ii)$. If in addition the primary equation is to be solved on a connected graph of axes, at least $2^{n-1}$ constituents are required \cite[Thm.~D]{Nstable}; Theorem~\ref{thm:support} below removes the alignment hypothesis.

\subsection{What stability can and cannot do}
\begin{proposition}[{\cite[Thm.~E]{Nstable}}]\label{prop:split}
In any stability condition, an extension of $U$ by $L$ with $\phi^+(L)<\phi^-(U)$ and additive mass splits. Consequently, for a smooth projective family over $\C[[s]]$, a perfect complex on the total space with prescribed generic fibre whose reduction has least mass may be chosen so that the first-order class of the family kills the Chern character of every Harder--Narasimhan factor of the reduction.
\end{proposition}

This adapts \cite[Lemma 41.3]{XIX}. It reorganizes a carrier that already exists, and it does not apply when the leading deformation has order $s^2$ as here. Two further negative observations: every compact subgroup of $U(n,n)$ containing the complex structure commutes with it, which rules out twistor spheres of complex structures fixing a secant class; and positivity of Hodge--Riemann type on $\Ext^\bullet$ yields at most weak semiregularity. We found no existence criterion for secant objects in dimension five coming from stability.

\section{Seeds for other fields}\label{sec:seeds}

For $K=\Q(\sqrt{-q})$, a supplied locus of codimension at most two in $D(5,5)$, or four with a certified conormal, would give all $K$-Weil sixfolds of every discriminant \Cref{\S9.3}. This matters most where cover constructions appear blocked \cite{r75}. The Euler characteristic imposes no constraint on fivefolds \cite{r131}. Since weighted half cubes are heavy outside $\Q(\ii)$, \Cref{\S11} suggested irregular seeds with more slopes per axis. This section summarizes \cite{Nseeds}.

Let $s^2=-q$. A \emph{seed} is a finitely supported integer function $m$ on $\prod_iX_i$, $X_i\subset\Q$, recording signed multiplicities of products of line bundles with centred slopes $x_i$. It is \emph{admissible} if $\sum m\,(x_i+s)(x_j-s)=0$ on every two-dimensional coordinate slice; this is the conservation law imposed by the primary equation. Its charge is $\gamma=\sum m\prod_i(x_i+s)/2s$ and its mass is $\sum|m|$.

\subsection{Support}
\begin{theorem}[{\cite[Thm.~2.1]{Nseeds}}]\label{thm:support}
If $m$ satisfies the slice law along the edges of a graph with $c$ components and $\gamma\ne0$, then $|\operatorname{supp}m|\ge2^{n-c}$, for any number of slopes per axis. For the complete graph and $n\ge3$, equality holds only for weighted half cubes.
\end{theorem}
\begin{proof}
Take a leaf $v$ of a spanning forest. Contracting all other axes with $(x_i+s)/2s$ gives a function on $X_v$ of nonzero charge which is orthogonal to the conjugate weight, by the law on the edge at $v$. So at least two layers over $X_v$ have nonzero charge. Induct.
\end{proof}

\subsection{Dependence on the field}
\begin{theorem}[{\cite[Thm.~3.1]{Nseeds}}]\label{thm:ten}
For every rational $q>0$ there is an admissible seed of nonzero charge on three axes consisting of ten constituents of multiplicity $\pm1$, with the same pattern for all $q$.
\end{theorem}

The slopes are $\pm\alpha,\pm\beta$ with $\alpha\beta=q$ and $\alpha^2\ne q$. Writing $a,A,b,B$ for $\alpha,-\alpha,\beta,-\beta$, the seed is $+1$ on $aaa,aaA,Aaa,AaA,aBa,AAb,bAA$ and $-1$ on $aab,ABA,baa$.

\begin{theorem}[{\cite[Thms.~3.2, 3.3]{Nseeds}}]\label{thm:rigid}
Let $n\ge4$. A fixed pattern of multiplicities is admissible with nonzero charge for only finitely many fields $\Q(\sqrt{-q})$. Consequently the least mass of an admissible seed for $\Q(\sqrt{-q})$ tends to infinity as $q$ runs through the squarefree integers.
\end{theorem}
\begin{proof}[Sketch]
Write $\langle f_1\cdots f_n\rangle$ for the sum of $\prod f_i$ against $m$ and $M_i$ for the vector of slopes on axis $i$. The slice law reads $\langle M_iM_j\cdots\rangle=-q\langle\cdots\rangle$ and allows an insertion $M$ to be moved between free axes. Suppose the slopes and $q$ vary over an irreducible variety $W$. Put $a=\langle\,\rangle$, $B=\langle M_1\rangle$ and $\mathcal K(t,t')=\langle M_1(t)M_4(t')\rangle$ on $W\times W$. Differentiating $\langle M_1M_2M_3M_4(t')\rangle=-q\,\mathcal K$ in $t$, and comparing with the derivatives of the three relations obtained by varying one pair at a time, shows that $\mathcal K^2/q(t)q(t')$ is constant. On the diagonal the constant is $a^2$. Thus $q(t)q(t')$ is a square in $\Q$ for rational points $t,t'$ when $a\ne0$. When $a=0$ the same conclusion comes from the constancy of $B^2/q$.
\end{proof}

The argument gives no rate of growth. It extends to arbitrary seeds, qualitatively, the rigidity known for factorized ones \cite[\S4]{Nfields}.

\subsection{Sizes on five axes}
An exhaustive enumeration of seeds with two slopes per axis gives the following least masses \cite[\S4]{Nseeds}.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
$q$&2&3&5&6&7\\\midrule
least mass, weighted half cube&29&44&80&69&124\\
least mass, any two-slope seed&29&21&80&69&36\\
$\dim\Ext^2$ at minimal gaps&2470&1200&22960&14246&3712\\\bottomrule
\end{tabular}
\end{center}
For comparison the rank of $HT^2\to H^\bullet$ on a secant class is $20$. Seeds in product form gain nothing from extra slopes. Giving three or more slopes to one or two axes cannot help for $q\in\{2,3,7\}$, and no gain was found for any $n\ge4$. Unrestricted supports on five axes were not searched exhaustively.

\subsection{The primary equation on every graph}
\begin{theorem}[{\cite[Thm.~5.1]{Nseeds}}]\label{thm:lift}
Let $G$ be a connected graph on $n$ axes and $q\ge1$. On the weighted half cube with multiplicities $Cq^{|c|/2}$, where $C=2^{b_1(G)}q^{\kappa(G)}$ and $\kappa(G)$ is the minimum over orientations of $\sum_v\fl{\deg^-(v)/2}$, and with $q$ orthogonal channel pairs per edge, the primary equation has a solution, affine linear in the deformation, in all $n+2|E|$ directions carried by $G$.
\end{theorem}
\begin{proof}[Sketch]
Lift to the cover with vertex set $\F_2^E$. There the exponent $|c|/2+\kappa$ splits as a sum over axes of local exponents, each edge changes only the two at its ends, and the multiplicity spaces are tensor products. Arrows along disjoint edges act on different factors. The Koszul signs are corrected by an explicit $\{\pm1\}$-valued rule on $\F_2^E$.
\end{proof}

This answers the existence question left open in \Cref{\S8.2}. The overhead is $2$ on $C_5$ and $64q^3$ on $K_5$. A locus on five axes shaped like a graph needs at least nine of the ten edges to reach $D(3,3)$, or eight if the two missing ones are disjoint \cite[\S6.1]{Nseeds}. In one numerical probe on $C_5$ with $q=2$, the quartic term has traceless parts of the kind seen in \Cref{\S8.5}.

For the unit Eisenstein seeds of \Cref{\S8.4} at $n=5$, numerical solutions of the primary equation were found when the periods run one way around a $5$-cycle, which carries ten directions. The same solver failed on denser supports \cite[\S5.5]{Nseeds}. No lift beyond the primary equation is known for any field other than $\Q(\ii)$.

On four curves, where codimension one would suffice, the equivariant Euler characteristic of an inversion-linearized object with positive Euler characteristic on a $K$-secant is at least $20$ whenever $|\Delta_K|\ge7$. Under the saturation hypotheses of earlier notes this leaves a defect of at least three \cite[Prop.~6.1]{Nseeds}.

\parthead{IV}{Beyond Weil classes}
\section{Seeds for non-Lefschetz classes}\label{sec:projector}

According to \cite{HT,LP}, what the Hodge conjecture for abelian varieties needs beyond split Weil classes includes the algebraicity of a derived Lie projector on two families: a tensor family $\mathcal T(F,I_1,n)$ with smallest member of dimension $32$ and a half-spin family $\mathcal S(F,m)$ with smallest member of dimension $64$. The reduction needs these at very general points for infinitely many parameters, so a single family settles at most itself. This section, from \cite{Nproj}, asks what a seed in the manner of \cite{Q} would look like there.

\subsection{Replacing the secant}
Let $M$ be a quadratic space containing $H^1(B)$ or $H^1(B)\oplus H^1(B)^*$, $\lie g$ the derived Hodge algebra and $\lie s\supset\lie g$ the derived Lefschetz algebra. The role of the secant class is played by a $\lie g$-invariant even spinor $v$ whose stabilizer in $\lie s$ is smaller than $\lie s$, and the role of the $n^2$ Weil directions by $T=\lie g\cap\textstyle\bigwedge^2HT^1$.

\begin{itemize}
\item For the tensor family there is no seed of half the dimension. By skew Howe duality $\bigwedge^\bullet(\C^n\otimes\C^n)$ has $\lie{sl}_n^2$-invariants only in the extreme degrees. The seed must live on the $32$-fold itself.
\item For the half-spin family $\bigwedge^4U$ contains an invariant, and a seed on a $32$-fold exists at the level of classes.
\item No such $v$ is a combination of pure spinors individually fixed by $\lie g$ \cite[Prop.~2.1]{Nproj}. Invariance holds only for the sum.
\end{itemize}

\begin{theorem}[{\cite[Thm.~4.2]{Nproj}}]\label{thm:r2}
On a member of the tensor family let $\sigma$ be a combination, with all coefficients nonzero, of the classes in $H^4$ of the partial swaps at the places of $F$. For generic $\epsilon$ the kernel of $\xi\mapsto\xi\lrcorner(\theta^2/2+\epsilon\sigma)$ on $HT^2$ is exactly the tangent space of the family. For the $32$-fold the rank of this map is $2008$.
\end{theorem}

The proof deforms away from $\theta^2$, whose kernel is the tangent space of the Siegel space, and checks that each irreducible summand of $\lie{sp}(V)$ outside $\lie g$ moves $\sigma$.

\subsection{A test case on four curves}
Among the test families compared in \cite{Nproj}, only the eightfolds of $\lie{so}(7)$ type of van Geemen and Verra \cite{vGV} admit a seed on a fourfold. On $E^4$ with $E=\C/\Z[\ii]$ let $\omega=p_0p_3+p_1p_2$. The invariant classes are $\mathcal V=\langle\cos\theta,\sin\theta,\omega\bar\omega\rangle$. Their common stabilizer is $\lie{so}(2,5)$, generated by a five-dimensional space $T_5$ of skew deformations inside the Gaussian Weil chart, so the transport of \cite[\S11]{Q} applies unchanged. In the frame adapted to the Gaussian structure the third invariant is the Cayley form.

\begin{theorem}[{\cite[Thm.~3.2]{Nproj}}]\label{thm:cayley}
Write $v=x\cos\theta+y\sin\theta+z(\cos\theta-4\omega\bar\omega)$ and $\rho=(x^2+y^2)/z^2$. The rank $r_2$ of $HT^2\to H^\bullet(E^4)$, $\xi\mapsto\xi\lrcorner v$, and the stabilizer of $v$ are as follows.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}\toprule
stratum&$r_2$&stabilizer&least integral $\chi$\\\midrule
$z=0$ (secant)&12&$\lie{sl}_8$&8\\
$\rho=1$&18&$\lie{so}_7\oplus\lie{so}_7$&16\\
$\rho=9$&22&$\lie{so}_8$&32\\
$\rho=0$&23&$\lie{so}_7\oplus\C$&56\\
otherwise&23&$\lie{so}_7$ generically&24\\\bottomrule
\end{tabular}
\end{center}
Here $(x,y,z)$ is real. The values of $r_2$ are certified, while the stabilizers were computed at sample points. Whenever $z\ne0$ the transported class has a nonzero exceptional component in $H^4$ of the eightfold.
\end{theorem}

The alternating sum $e(v)=\sum(-1)^kr_k$ equals $r_2-14$ and is positive off the secant line, whereas for secants it is $-2$. In this lattice, however, $\chi-e(v)\ge12$ off the secant line, so no simple object with such a class is semiregular. Other lattices in the same rational space were not examined.

\subsection{Twelve line bundles}
Slopes in the six-dimensional space spanned by $\theta$ and five anticommuting Hermitian forms admit an exact calculus. Twelve line bundles at the vertices of a cross-polytope in this space, with consistent shifts, have Chern character $8(\cos\theta-\omega\bar\omega)$ on the stratum $\rho=9$. The diagonal part of the primary equation has a unique solution, linear in all five directions of $T_5$. The full primary equation is solved along each coordinate axis separately \cite[\S5]{Nproj}.

Three difficulties stand in the way of more. A moment identity forbids supporting the seed on the locus where the curvature is confined to one line. With several directions active, paths between constituents land in high-dimensional $\Ext^2$ groups. And a leading tangent whose very general member has full Hodge group leaves no rational summand inert, so designs that park unwanted moments on idle line bundles fail. We have no complete solution and no cycle.

\section{Assessment}\label{sec:outlook}

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.67\textwidth}@{}}\toprule
Direction&Outcome\\\midrule
Transfer law&Proved for all lengths on paths in increasing order.\\
Directed periods on $C_n$&Selection rule from Fourier symmetry. No obstruction below order ten. The first obstruction exists and is removable; all orders open.\\
Denser graphs, $n=5$&At most $20$ of $25$ dimensions for scalar arrows with fixed channels.\\
Matrix phases, large $n$&At most four edges per axis under fixed channels when the pure cubic term vanishes.\\
Other fields&Primary equation solved on all graphs. Seed size unbounded in $q$ for $n\ge4$. No higher lift.\\
Hyperkähler sources&Excluded for $n\ge3$ by representation theory.\\
Stable secant objects&Compatible with stability; no existence criterion.\\
Lie projectors&Formalism and one partial test case.\\\bottomrule
\end{tabular}
\end{center}

The half cube turns out to be more rigid than \cite{C} could show. Its higher obstructions along paths are computed exactly by a two-state transfer matrix, the symmetry behind that matrix is a classical duality of each elliptic curve, and the number of channels an elliptic curve offers is capped by an elementary count. Together these suggest that constructions of this type produce loci whose dimension grows linearly in $n$. Escaping that growth requires constituents or arrows of a different nature.

Four questions seem worth pursuing.
\begin{enumerate}
\item Determine the responses of the obstructions in grades $(3,1,3)$ and $(1,3,1,3,1)$ to the available controls. A conceptual evaluation of the grade $(1,3,1)$, in the spirit of \S\ref{sec:proof}, would be the natural first step.
\item Find an intrinsic derivation of the two-strand picture, for instance a complex in which each strand is a single morphism.
\item Look for seeds whose constituents are not products over elliptic curves, or for arrows mixing several channels, where Theorem~\ref{thm:four} and Theorem~\ref{thm:support} do not apply.
\item Decide whether some lattice in the space of Cayley classes contains a class with $\chi\le e(v)$.
\end{enumerate}

\paragraph{Reproducibility.} The scripts \src{checks/lawproof.py}{lawproof.py}, \src{checks/fourier.py}{fourier.py} and \src{checks/multigrade.py}{multigrade.py} in \href{\repourl/tree/main/checks}{\texttt{checks/}} accompany Parts~I and~II, and those in \href{\repourl/tree/main/notes}{\texttt{notes/}} accompany Parts~III and~IV. They verify finite instances and identities and do not replace proofs.

\section{Formalization and provenance}\label{sec:formal}

\subsection{What has been checked in Lean}

The \href{\repourl/tree/main/lean}{Lean~4 development} accompanying \cite{C} has been extended to this paper and to the notes \cite{Ndense}--\cite{Nproj}. It builds on Mathlib and reuses modules of the Tau Ceti library \cite{tauceti} for special contractions and for subdirect products of Lie algebras. As before, the development contains no abelian varieties, Dolbeault complexes or Hodge structures. It checks the combinatorial, algebraic and arithmetic content of the arguments. Every geometric or analytic input is either built into the definitions of a model or stated as an explicit hypothesis, and no axioms beyond the three standard ones of Lean are used. A conditional theorem certifies a deduction and says nothing about its inputs. The parts are mostly independent, so a result proved in one part often enters another as a hypothesis.

For Theorem~\ref{thm:law} the checked chain begins with the recursion in the balanced gauge. The sum over all plane binary trees in that gauge, with the signs of \S\ref{ssec:gauge}, is shown for every length to equal the sum over pairs of strands and hence the right-hand side of the theorem. The passage from the Dolbeault complexes to this recursion, which is the content of Lemma~\ref{lem:compare} and Proposition~\ref{prop:reduce}, is covered only in part.

{\small
\renewcommand{\arraystretch}{1.2}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.2\linewidth}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule
Result & Checked in Lean & Assumed\\
\midrule
\endhead
Thm.~\ref{thm:law}, Cor.~\ref{cor:consequences} & The identity in every flow class and every length; the two consequences. & $D_h(c)$ is the output of the recursion in the balanced gauge.\\
Lem.~\ref{lem:gauge} & The phase identities; independence of outside bits along closed walks. & The rescaling of cochains.\\
Lem.~\ref{lem:sieve} & The count and placement of homotopies for general $m$. & The rules of the local calculus.\\
\S\ref{sec:proof}.3, Lem.~\ref{lem:compare} & Associativity, Leibniz rule, cohomology and contractions of the local model. & The global algebra $\cA$ is not built.\\
Lem.~\ref{lem:inv}, Prop.~\ref{prop:reduce} & Vanishing of cohomology; gauge invariance in an abstract graded algebra; removal of the nonvanishing assumption. & A Künneth description of $H(\cA_\nu)$; agreement for nonvanishing $\kappa$.\\
Lem.~\ref{lem:shapes}--\ref{lem:sign} & The full statements for every length, from the sum over all trees to the sum over strands. & The calculus of the balanced gauge.\\
\S\ref{sec:proof}.7 & Evaluation of the sum over strands by induction on the length. & No inputs.\\
Lem.~\ref{lem:kernel}, \ref{lem:chars} & The commutator identities; the group $\Gamma$ and the characters. & Intertwining of curvatures, or the sign rule of \cite{cyclic}.\\
Prop.~\ref{prop:inv} & Equality of amplitudes; classification of flat cocycles on $X_{C_n}$. & Naturality of the transform.\\
Thm.~\ref{thm:select}, \S\ref{sec:fourier}.4 & The selection rule for curvature functions; corrections and matching terms. & Invariance of the curvature; the linear trace relation.\\
Lem.~\ref{lem:bianchi}, Prop.~\ref{prop:pattern} & Closedness; the pattern, its converse and the least orders. & The Bianchi identity; the selection rule.\\
Cor.~\ref{cor:eight} & Classification of all admitted classes with $|\nu|\le4$. & The selection rule.\\
Prop.~\ref{prop:control}, \S\ref{sec:directed}.3 & Admissibility and injectivity; the response; triangular cancellation. & The response is the derivative in $\bar z_{a+1}$.\\
\S\ref{sec:dense} & At most $21$ active coordinates; solutions of the quaternionic system; the arithmetic of the table. & The normal form of Prop.~\ref{prop:quat}; the computed values of $b_1$ and $B$.\\
Prop.~\ref{prop:phases8} & The crossing identity on cochains; phases for crossing-free orders. & No inputs.\\
Thm.~\ref{thm:four}, Cor.~\ref{cor:four} & The full argument from the identity for $\nabla x_j$ to $r\le4$; extraction and counting. & An algebraic model of sections on an elliptic curve; the shape of the cubic term.\\
Thm.~\ref{thm:k3} & Vanishing of every compatible representation of $\lie{sl}_{2n}$; the product decomposition over $\C$. & Semisimplicity and the subdirect product.\\
Prop.~\ref{prop:secant}, \ref{prop:aligned} & Roots, discriminant and nonalignment; the moment problem and the restriction over $\Q$. & The formulas for charges.\\
Thm.~\ref{thm:support}, \ref{thm:ten}, \ref{thm:rigid} & The full statements, including the equality case and the growth of the least mass. & No inputs.\\
Thm.~\ref{thm:lift} & Local exponents, the sign rule, the assembled solution and the overheads. & The reduction of $\delta^2=-\ev(\xi)$.\\
\S\ref{sec:projector}, Thm.~\ref{thm:r2} & Absence of invariants in intermediate exterior powers; generic kernels of pencils. & The stabilizer computation in $\lie{sp}(V)$.\\
Thm.~\ref{thm:cayley}, \S\ref{sec:projector}.3 & Least integral $\chi$; the bound on $\chi-e(v)$; the twelve-vertex seed. & The lattice, the form $\chi$, the values of $r_2$ and a coordinate model of characters.\\
\bottomrule
\end{longtable}}

Two arguments differ from those in the text. For Theorem~\ref{thm:k3} the formal proof restricts to three commuting $\lie{sl}_2$-triples and avoids the classification of highest-weight modules. For the exterior powers in \S\ref{sec:projector}.1 it uses a Casimir identity in place of skew Howe duality. The observation on $H^2$ candidates in \S\ref{sec:directed}.1 is proved for all $n\ge6$.

The following are not formalized: the comparison of the two global recursions in Lemma~\ref{lem:compare}, the numerical results of \S\ref{ssec:ten}, the derivation of Proposition~\ref{prop:quat} and the dimension count in Theorem~\ref{thm:twenty}, the interlacing statement in Proposition~\ref{prop:secant}, Proposition~\ref{prop:split}, the minimality of the masses in \S\ref{sec:seeds}.3, and the stabilizers in Theorem~\ref{thm:cayley}. A \href{\repourl/blob/main/PROOF_MAP.md}{proof map} links each item, including further results of the supplementary notes, to its Lean declarations, and a \href{\repourl/blob/main/INPUTS.md}{list of inputs} records the hypotheses.

Eleven self-contained statements from this paper are added to the independent targets for Lean's Comparator. Among them are the core of Theorem~\ref{thm:k3}, the moment problem behind Proposition~\ref{prop:aligned}, Theorem~\ref{thm:support} for connected graphs, the finiteness statement of Theorem~\ref{thm:rigid}, the exclusion of obstructions below order ten in Corollary~\ref{cor:eight}, and the sign rule behind Theorem~\ref{thm:lift}.

The formalization led to several corrections of an earlier draft. Corollary~\ref{cor:four} is now restricted to the pure cubic term, because a diagonal correction at order two can absorb part of that term in a single block. On the wheel $W_4$ in \S\ref{sec:dense}.2 the hub conditions admit solutions with two outgoing and two incoming spokes, so the claim that no solution exists was withdrawn; the bound of Theorem~\ref{thm:twenty} is unaffected. Proposition~\ref{prop:pattern} now requires that the arc of the chord lie in the support. In \S\ref{sec:fourier} the complementary alternatives for corrections and for terms with a single factor $\eps_v$ were added, and the extension of Proposition~\ref{prop:inv} to open paths was qualified. The roots in Proposition~\ref{prop:secant} lie on the real projective line, the growth in Theorem~\ref{thm:rigid} is along squarefree $q$, and the bound $\chi-e(v)\ge12$ holds off the secant line. The sign of $H_k$ in \S\ref{ssec:gauge} was adjusted so that it is counted once in the recursion. A few minor hypotheses were made explicit.

\subsection{Contributions and use of AI}

Aditya Bhattad supplied the source notes \cite{Q} and \cite{hecke}--\cite{HT}, set the direction of the project and requested its formalization and publication. Those notes were written in January 2027 by AI research agents in a workspace he directed.

Grok~5, working as an agent in Grok Build, selected the specific questions, found and proved the results of this paper, searched the literature, wrote the text, the supplementary notes \cite{Ndense}--\cite{Ntransfer} and the computational checks, and designed and wrote the Lean formalization. No independent human verification of the proofs or of their correspondence with the Lean statements is claimed.

\newcommand{\cyurl}{https://github.com/openai/math/blob/8e890adaa4d665e4db5414bfd2fabf829ffbf1a8/preprints/Calabi-Yau-finiteness-and-the-deformation-classification-of-hyperkahler-manifolds-January-2-2027}

\end{document}